\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{{}^{\top}}

\newcommand{\cV}{\mathcal V}
\newcommand{\hS}{\widehat\Sigma}

\newcommand{\Em}{\mathcal E_{\mathrm{mask}}}
\newcommand{\El}{\mathcal E_{\mathrm{lat}}}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\spn}{span}

\title{Latent Prediction Against Masked Reconstruction:\\A Finite-Sample Threshold Under Nuisance}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Joint-embedding predictive methods predict the representation of one view from another view. Masked autoencoders reconstruct the other view itself. For linear encoders both can find the shared signal if the amount of data is unlimited, and what happens for finite samples has been named as open. We compare the two in a two-view model with a shared signal of rank $r$, nuisance of variance $\nu$ that is specific to each view, and isotropic noise. The encoder of latent prediction with whitened embeddings has an excess risk whose law does not depend on $\nu$ at all, for every sample size $n$. The encoder of masked reconstruction has the same leading term $c/n$ and in addition a term $\kappa\nu^2/n^2$. So for large $\nu$ it needs about $\kappa\nu^2/(\eta c)$ samples to come within a factor $1+\eta$ of $c/n$, and it is inconsistent if $\nu$ grows in proportion to $n$. We give the expansion uniformly in $\nu$, with explicit $c$ and $\kappa$. We also show that no encoder has a smaller constant than $c$ in the local asymptotic minimax sense if the noise covariances are unrestricted. So latent prediction with whitened embeddings is efficient, uniformly in the nuisance. If the noise is known to have the special form of the model, smaller constants are possible: a ridge in the whitening lowers the first-order constant for all $\nu$ at once under a simple condition. For deep networks with whitened inputs and separate encoders for the two views the invariance under the nuisance holds for gradient descent, for every loss that depends on the data only through the embeddings.
\end{abstract}

\section{Introduction}

A joint-embedding predictive architecture predicts the embedding of one view of a scene from another view. A masked autoencoder predicts the other view itself. Latent prediction can ignore what is specific to one view, while reconstruction has to spend capacity on it. That joint embedding is preferable if irrelevant features are strong has been shown in \cite{assel} for unlimited data, and an extension to finite samples is named there as future work. In \cite{align} linear alignment and linear prediction across two modalities are compared at the population level, and finite-sample thresholds are stated to remain open.

We give such a comparison in a linear two-view model. At the population level linear latent prediction with whitened embeddings is canonical correlation analysis, and linear masked reconstruction is reduced-rank regression. In the model below both find the signal as the sample size $n$ tends to infinity for a fixed nuisance. The difference is in the finite-sample error.

\paragraph{Results.} Let $\nu$ be the variance of the nuisance, $\El$ and $\Em$ the excess risks of the two encoders, and $c$, $\kappa$ the constants in \eqref{eq:constants}.
\begin{itemize}
\item \emph{Exact invariance} (Proposition \ref{prop:inv}). For every $n$ the law of $\El$ does not depend on $\nu$.
\item \emph{Threshold} (Theorem \ref{thm:main}, Corollary \ref{cor:threshold}). $\E\El=\frac cn+O(n^{-2})$ uniformly in $\nu$, and
\[
\E\Em=\frac cn+\frac{\kappa\nu^2}{n^2}+O\Bigl(\frac{\nu^3}{n^3}+\frac{1+\nu}{n^2}\Bigr)
\]
uniformly in $\nu$. Masked reconstruction comes within a factor $1+\eta$ of $c/n$ only from about $\kappa\nu^2/(\eta c)$ samples on if $\nu$ is large, and $\E\Em$ stays above a positive constant if $\nu/n$ does.
\item \emph{Efficiency} (Theorem \ref{thm:lam}). If the noise covariances are unrestricted, $c$ is a lower bound for the local asymptotic minimax risk. Latent prediction attains it for every $\nu$.
\item \emph{Structured noise} (Theorems \ref{thm:ridge} and \ref{thm:iso}). A ridge in the whitening can lower the first-order constant for all $\nu$ at once. We also give a lower bound if the noise is known to be isotropic outside the nuisance.
\item \emph{Deep encoders} (Proposition \ref{prop:deep}). For separate networks for the two views, each with a linear first layer and whitened inputs, trained by gradient descent, the law of the excess risk does not depend on $\nu$ for latent prediction, and also for a reconstruction of the whitened view.
\end{itemize}

\paragraph{Previous work.} The minimax rate of canonical correlation analysis is known \cite{ma}. Contrastive learning and autoencoders without masking are compared in a spiked model with heteroscedastic noise in \cite{ji}. If the whole input is reconstructed from a randomly masked one, the same upper bound as for contrastive learning is shown there. The noise in that work is independent across coordinates, so that the two masked parts have independent noise, while here the nuisance is correlated across the coordinates of a view, and we follow its variance. Masked linear autoencoders under coordinate-wise nuisance are analysed in \cite{masked}. Detection thresholds for cross-covariances and partial least squares if the dimension grows with $n$ are in \cite{swain,mergny}. New here are the exact invariance, the second-order term and the scaling in $\nu/n$ of masked reconstruction, and the constants.

\section{Setting}

The two views of a latent signal $s\sim N(0,I_r)$ are
\begin{equation}\label{eq:model}
x_v=As+B_vn_v+\sigma e_v\in\R^d,\qquad v=1,2,
\end{equation}
with $n_v\sim N(0,\nu I_q)$, $e_v\sim N(0,I_d)$, all independent. Here $A=U\diag(a_1,\dots,a_r)$ with $a_i>0$ and $U\T U=I_r$, and $B_v$ has orthonormal columns with $A\T B_v=0$. So $q\le d-r$, and we assume $q\ge1$ and $\sigma>0$. We call $B_vn_v$ the \emph{nuisance}. There are $n>2d$ independent samples. We write $\Sigma_{vw}$ for the population covariances, $\hS_{vw}$ for the sample covariances without centring, $P=UU\T$, $s_i=a_i^2+\sigma^2$ and $\gamma_i=a_i^2/s_i$. Thus $\Sigma_{12}=AA\T$ and $\Sigma_{vv}=AA\T+\nu B_vB_v\T+\sigma^2I$.

\paragraph{Encoders.} \emph{Masked reconstruction} takes the best linear map of rank $r$ from $x_1$ to $x_2$ on the sample. It is $\widehat U\widehat U\T\hS_{21}\hS_{11}^{-1}$, where $\widehat U$ consists of the top $r$ eigenvectors of $\hS_{21}\hS_{11}^{-1}\hS_{12}$. Its encoder is $\widehat U\T\hS_{21}\hS_{11}^{-1}$. \emph{Latent prediction with whitened embeddings} takes two linear encoders into $\R^r$, one for each view, whose embeddings have the sample covariance $I_r$, and minimizes the mean squared difference of the embeddings. The solution is canonical correlation analysis, and the encoder for view 1 is spanned by the top $r$ solutions $w$ of $\hS_{12}\hS_{22}^{-1}\hS_{21}w=\rho\,\hS_{11}w$.

\paragraph{Excess risk.} For an encoder $E\in\R^{r\times d}$ let the risk be \[\min_F\E|s-FEx_1|^2,\]
the error of the best linear probe for the signal, and let the excess $\mathcal E(E)$ be the risk minus its minimum over all $E\in\R^{r\times d}$. Let $M=\Sigma_{11}^{-1/2}A$, and let $P_\cV$ be the orthogonal projector onto the space $\cV=\Sigma_{11}^{1/2}\row(E)$. Then
\begin{equation}\label{eq:excess}
\mathcal E(E)=\tr\bigl(M\T(I-P_\cV)M\bigr)=\sum_i\gamma_i\,\bigl(1-u_i\T P_\cV u_i\bigr),
\end{equation}
where $u_i$ are the columns of $U$. Indeed for $E$ of rank $r$ the explained part of the variance is
\[
\tr\bigl(A\T E\T(E\Sigma_{11}E\T)^{-1}EA\bigr),
\]
and $\Sigma_{11}$ commutes with $P$, so $M=U\diag(a_i/\sqrt{s_i})$. So $0\le\mathcal E\le\sum_i\gamma_i$, and $\mathcal E=0$ exactly for $\row(E)=\spn U$.

If $\cV$ is the span of the columns of $U+Y$ with $P Y=0$, then \eqref{eq:excess} gives for small $Y$
\begin{equation}\label{eq:quad}
\mathcal E=\sum_i\gamma_i|Y_i|^2+O(|Y|^3),
\end{equation}
since the projector onto $\cV$ is $(U+Y)(I+Y\T Y)^{-1}(U+Y)\T$.

Let
\begin{equation}\label{eq:constants}
c=(d-r)\sum_{i=1}^r\frac{\sigma^2(2a_i^2+\sigma^2)}{a_i^2(a_i^2+\sigma^2)},\qquad
\kappa=q(d-r)\sum_{i=1}^r\frac{a_i^2+\sigma^2}{a_i^6}.
\end{equation}

Constants $C,c_0,c_1>0$ may depend on $d,r,q,a$ and $\sigma$, but not on $n$ and $\nu$.

\begin{lemma}\label{lem:moments}
Let $x=x^{(n)}$ be a random vector of fixed dimension whose entries are the entries of $\hS-\Sigma$ for the sample covariance of a centred normal law on a fixed space, and of $n^{-1/2}H$ for a matrix $H$ of independent standard normal entries that is independent of $\hS$. Let $F$ be a measurable function with $0\le F\le C$ that is real analytic near $0$ with $F(0)=0$, and let $Q$ be its quadratic Taylor polynomial at $0$. Then $|\E F(x)-\E Q(x)|\le Cn^{-2}$.
\end{lemma}
\begin{proof}
$F$ has a minimum at 0, so it has no linear part, and $F=Q+K+O(|x|^4)$ on $|x|\le\delta$ with a cubic form $K$. We have $\PP(|x|>\delta)\le Ce^{-c_0n}$, and $\E|x|^m\le C_mn^{-m/2}$. So replacing $F$ by $Q+K$ costs $O(n^{-2})$. The third mixed moments of the entries of $\hS-\Sigma$ are $n^{-2}$ times third cumulants of a single summand. A monomial in $K$ with an odd number of factors from $H$ has mean 0, and one with two factors from $H$ and one from $\hS-\Sigma$ has mean 0 by independence. So $\E K(x)=O(n^{-2})$.
\end{proof}

\section{The nuisance and latent prediction}

\begin{proposition}[Invariance]\label{prop:inv}
For every $n$ the law of the excess risk $\El$ of latent prediction with whitened embeddings is the same for all $\nu\ge0$ and all $B_1,B_2$ as above.
\end{proposition}
\begin{proof}
Let $T_v=I+\bigl(\frac{\sigma}{\sqrt{\nu+\sigma^2}}-1\bigr)B_vB_v\T$. Then $T_vA=A$. The components of $B_vn_v+\sigma e_v$ along $B_v$ have the variance $\nu+\sigma^2$, which $T_v$ scales to $\sigma^2$. So $(T_1x_1,T_2x_2)$ has the law of the model with $\nu=0$. The equation for $w$ is equivariant: for the transformed data its solutions are $T_1^{-1}w$ with the same $\rho$. So the embeddings $w\T x_1$ do not change, and neither does the risk. The same applies to the minimal risk.
\end{proof}

For masked reconstruction the invariance holds for view 1, but not for view 2: the least squares fit is equivariant under invertible maps of its input and not of its target. For the analysis we need the following representation. Let
\[
D=\diag\Bigl(\frac{a_i^4}{a_i^2+\sigma^2}\Bigr),\qquad \tau=\frac\nu n .
\]

\begin{lemma}\label{lem:rep}
Let $\Sigma=AA\T+\sigma^2I$, let $\hS$ be the sample covariance of $n$ vectors with the law $N(0,\Sigma)$, and let $H\in\R^{d\times d}$ and $Z\in\R^{q\times d}$ have independent standard normal entries, all independent. Put
\[
G=C_0\hS^{1/2}+n^{-1/2}\Sigma_\varepsilon^{1/2}H+\sqrt\tau\,B_2Z,\qquad C_0=AA\T\Sigma^{-1},\quad\Sigma_\varepsilon=\Sigma-C_0\Sigma C_0\T.
\]
Then $\Em$ has the law of \eqref{eq:excess} with $\cV=\Sigma^{1/2}\hS^{-1/2}\mathcal W$, where $\mathcal W$ is the span of the top $r$ eigenvectors of $G\T G$.
\end{lemma}
\begin{proof}
With $T_1$ as above, replacing $x_1$ by $T_1x_1$ changes the encoder $E$ to $ET_1^{-1}$ and does not change the embedding. So we may take $x_1=As+\sigma e_1$. Then $x_2=C_0x_1+\xi$ with $\xi\sim N(0,\Sigma_\varepsilon+\nu B_2B_2\T)$ independent of $x_1$. So $\hS_{21}\hS_{11}^{-1/2}=C_0\hS_{11}^{1/2}+\frac1n\sum_t\xi_tx_{1,t}\T\hS_{11}^{-1/2}$. Given the $x_{1,t}$, the last term has independent columns with the law $N(0,\frac1n(\Sigma_\varepsilon+\nu B_2B_2\T))$. So $\hS_{21}\hS_{11}^{-1/2}$ has the law of $G$, jointly with $\hS_{11}=\hS$. Here $\widehat U$ consists of the top $r$ eigenvectors of $GG\T$, and $E=\widehat U\T G\hS^{-1/2}$. The row space of $\widehat U\T G$ is $\mathcal W$.
\end{proof}

If $\hS$ is replaced by $\Sigma$ and $H$ by 0, then $G\T G$ becomes $UDU\T+\tau Z\T Z$, since $C_0\T B_2=0$ and $\Sigma^{1/2}C_0\T C_0\Sigma^{1/2}=UDU\T$. For $\tau\ge0$ let
\begin{equation}\label{eq:psi}
\Psi(\tau)=\E\sum_i\gamma_i\,(1-u_i\T P_\tau u_i),
\end{equation}
where $P_\tau$ is the projector onto the span of the top $r$ eigenvectors of $UDU\T+\tau Z\T Z$. If the $r$-th eigenvalue is not larger than the next one, we take a choice of these eigenvectors with the smallest sum.

\section{The excess risk of masked reconstruction}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item[(a)] $|\Psi(\tau)-\kappa\tau^2|\le C\tau^3$ for all $\tau\ge0$.
\item[(b)] For all $\nu\ge0$ and $n>2d$
\[
\Bigl|\E\Em-\frac cn-\Psi\Bigl(\frac\nu n\Bigr)\Bigr|\le C\Bigl(\frac{1+\nu}{n^2}+e^{-c_1n/\nu}\Bigr),
\]
\begin{equation}\label{eq:exp}
\Bigl|\E\Em-\frac cn-\frac{\kappa\nu^2}{n^2}\Bigr|\le C\Bigl(\frac{1+\nu}{n^2}+\frac{\nu^3}{n^3}\Bigr).
\end{equation}
\item[(c)] $|\E\El-\frac cn|\le Cn^{-2}$ for all $\nu\ge0$ and $n>2d$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $K=Z\T Z$ and $f=\sum_i\gamma_i(1-u_i\T P_\tau u_i)$. If $\tau|K|\le\frac14\min_iD_i$, the top $r$ eigenspace is separated from the rest and analytic in $\tau K$. It is the span of $U+Y$ with $PY=0$ and $Y=\tau(I-P)KUD^{-1}+O(\tau^2|K|^2)$. By \eqref{eq:quad} $f=\tau^2\sum_i\gamma_iD_i^{-2}|(I-P)Ku_i|^2+O(\tau^3|K|^3)$. If $\tau|K|$ is larger, both $f$ and the quadratic term are at most $C\tau^3|K|^3$. So the estimate holds for all $Z$. Now $Ku_i=Z\T(Zu_i)$, and $(I-P)Z\T$ is independent of $Zu_i$, so $\E|(I-P)Ku_i|^2=(d-r)\,\E|Zu_i|^2=q(d-r)$. Since $\gamma_iD_i^{-2}=s_i/a_i^6$, the mean of the quadratic term is $\kappa\tau^2$.

(b) By Lemma \ref{lem:rep} $\E\Em=\E F(x,y)$ with $x=(\hS-\Sigma,n^{-1/2}H)$ and $y=\sqrt\tau Z$, where $0\le F\le C$ and $F$ is real analytic for $|x|,|y|\le\delta$, since $G\T G$ is near $UDU\T$ there. Moreover $F(0,0)=0$, $\E F(0,y)=\Psi(\tau)$, and $F(x,0)$ is the excess for $\nu=0$. Consider
\[
R(x,y)=F(x,y)-F(x,0)-F(0,y),\qquad R_+(x,y)=\tfrac12\bigl(R(x,y)+R(x,-y)\bigr).
\]
$R_+$ vanishes for $x=0$ and for $y=0$ and is even in $y$. So for $|x|,|y|\le\delta$ we have $R_+(x,y)=\ell(y)\cdot x+O(|x|^2|y|^2)$ with $|\ell(y)|\le C|y|^2$. Since $y$ is symmetric and independent of $x$, and $\E x=0$,
\[
\bigl|\E\bigl[R\,1_{|x|\le\delta}1_{|y|\le\delta}\bigr]\bigr|\le C\,\E|y|^2\,\bigl(\bigl|\E\,x1_{|x|\le\delta}\bigr|+\E|x|^2\bigr)\le C\,\frac\tau n .
\]
The complement of the event has a probability of at most $C(e^{-c_0n}+e^{-c_1/\tau})$, and $|R|\le C$. Since $\tau/n=\nu/n^2$, it remains to show that $\E F(x,0)=\frac cn+O(n^{-2})$.

By Lemma \ref{lem:moments} we need the quadratic part of $F(x,0)$. The encoder is spanned by the rows of $\widehat U\T(C_0+J)$ with $J=n^{-1/2}\Sigma_\varepsilon^{1/2}H\hS^{-1/2}$. The rows of $\widehat U\T C_0$ lie in $\spn U$ and $\widehat U$ can be chosen as $U+O(|x|)$, so the row space is the span of the columns of $U+W$ with $PW=0$ and $W=(I-P)J\T U\diag(\gamma_i)^{-1}+O(|x|^2)$, as $U\T C_0=\diag(\gamma_i)U\T$. Since $\Sigma^{1/2}u_i=\sqrt{s_i}\,u_i$ and $(I-P)\Sigma^{1/2}$ commutes with $P$, in \eqref{eq:quad} we have
\[
Y_i=\frac1{\sqrt n\,\gamma_i\sqrt{s_i}}(I-P)H\T\Sigma_\varepsilon^{1/2}u_i+O(|x|^2).
\]
$\Sigma_\varepsilon$ is diagonal on $\spn U$ with the entries $s_i-a_i^4/s_i=\sigma^2(2a_i^2+\sigma^2)/s_i$. So the mean of the quadratic part is
\[
\frac{d-r}n\sum_i\gamma_i\,\frac{\sigma^2(2a_i^2+\sigma^2)}{s_i}\,\frac1{\gamma_i^2s_i}=\frac cn .
\]
This proves the first bound. The second one follows with (a) and $e^{-c_1/\tau}\le C\tau^3$.

(c) By Proposition \ref{prop:inv} let $\nu=0$. This is the case $\lambda=0$ of Theorem \ref{thm:ridge} below.
\end{proof}

\begin{corollary}\label{cor:threshold}
\begin{enumerate}
\item[(a)] For $\eta>0$ let $n_\eta(\nu)>2d$ be the smallest number such that $\E\Em\le(1+\eta)\frac cn$ for all $n\ge n_\eta(\nu)$. Then $n_\eta(\nu)=(1+o(1))\,\frac{\kappa\nu^2}{\eta c}$ as $\nu\to\infty$. The corresponding number for latent prediction does not depend on $\nu$.
\item[(b)] For every $\tau_0>0$ there are $\psi_0>0$ and $n_0$ such that $\E\Em\ge\psi_0$ for all $n\ge n_0$ and $\nu\ge\tau_0n$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $n\ge\theta\kappa\nu^2/(\eta c)$ with $\theta>0$ fixed. Multiplied by $n$, the error in \eqref{eq:exp} is at most $C(\frac{1+\nu}n+\frac{\nu^3}{n^2})=O(\nu^{-1})$. The second-order term, multiplied by $n$, is $\kappa\nu^2/n$. It is at most $\eta c/\theta$, which is below $\eta c$ for $\theta>1$. For $\theta<1$ and $n=\lceil\theta\kappa\nu^2/(\eta c)\rceil$ it tends to $\eta c/\theta>\eta c$.

(b) Suppose not. Then there are $n_k\to\infty$ and $\nu_k\ge\tau_0n_k$ with $\E\Em\to0$, and we may assume $\tau_k=\nu_k/n_k\to\tau\in[\tau_0,\infty]$. Realize the variables of Lemma \ref{lem:rep} on one space with the same $Z$ for all $k$. Along a subsequence $x\to0$ and $\Em\to0$ almost surely. Fix an outcome and let $\mathcal W$ be a limit point of the spaces $\mathcal W_k$. Since $\Em\to0$, $\mathcal W=\spn U$. If $\tau<\infty$, then $\mathcal W$ is invariant under the limit $UDU\T+\tau Z\T Z$ of $G\T G$, so $(I-P)Z\T ZU=0$. This is a null event. If $\tau=\infty$, then $G\T G/\tau_k\to Z\T Z$, and $\mathcal W$ is spanned by eigenvectors for $r$ of its largest eigenvalues. Almost surely $Z\T Z$ has rank $q$. So $\mathcal W$ contains the row space of $Z$ if $q\le r$ and is contained in it if $q\ge r$. As $q\le d-r<d$, almost surely neither holds for $\mathcal W=\spn U$.
\end{proof}

The mechanism is this. The eigenvectors $\widehat U$ absorb a part of the nuisance of view 2, of order $\sqrt{\nu/n}$, and this error meets the regression noise, which carries the same nuisance. The product is an error of order $\nu/n$ in the encoder. Whitening of view 2 removes the nuisance before this can happen.

For $q\ge r$ the limit of $\Psi(\tau)$ for $\tau\to\infty$ is $(1-\frac rd)\sum_i\gamma_i$, the excess of a random encoder: the top $r$ eigenvectors of $Z\T Z$ span a uniformly distributed subspace, and its projector has the mean $\frac rdI$.

\section{Efficiency}

Is $c$ the best possible constant? Consider the larger model
\begin{equation}\label{eq:large}
x_v=W_vs+\varepsilon_v,\qquad\varepsilon_v\sim N(0,\Psi_v),
\end{equation}
with $W_v$ of rank $r$ and arbitrary positive definite $\Psi_v$. The excess $\mathcal E_\theta$ is defined as before, with $\theta=(W_1,W_2,\Psi_1,\Psi_2)$.

\begin{theorem}[Efficiency]\label{thm:lam}
Let $\theta$ be a point of the model \eqref{eq:model} with any $\nu\ge0$. For every sequence of encoders $\widehat E_n$ that are measurable functions of $n$ samples
\[
\lim_{\delta\to\infty}\liminf_{n\to\infty}\sup_{|h|\le\delta}n\,\E_{\theta+h/\sqrt n}\,\mathcal E_{\theta+h/\sqrt n}(\widehat E_n)\ge c ,
\]
where $h$ runs over perturbations of the parameters of \eqref{eq:large}. Latent prediction with whitened embeddings attains this bound: $\sup_{|h|\le\delta}n\,\E_{\theta+h/\sqrt n}\,\mathcal E_{\theta+h/\sqrt n}\to c$ for every $\delta$. At the points of the model \eqref{eq:model} $n\,\E\El\to c$ uniformly in $\nu\ge0$.
\end{theorem}
\begin{proof}
The last statement is Theorem \ref{thm:main} (c). \emph{Attainment.} The excess of latent prediction is a function of the joint population covariance $S$ and the sample covariance, which is analytic in both near $(S_\theta,S_\theta)$, since the $r$-th canonical correlation is positive and the next one is 0. It is 0 if the two are equal, for all $S$ in the model \eqref{eq:large}. So the bounds in the proof of Lemma \ref{lem:moments} hold uniformly for such $S$ near $S_\theta$, and $n\,\E\mathcal E=c(S)+O(\frac1n)$ with a continuous function $c(S)$ with $c(S_\theta)=c$.

\emph{Lower bound.} It is enough to consider a submodel. Let $v_1,\dots,v_{d-r}$ be an orthonormal basis of the complement of $\spn U$ of eigenvectors of $\Sigma_{11}$, with the eigenvalues $\phi_j$. For $t\in\R^{(d-r)\times r}$ near 0 let
\[
\Sigma_{12}(t)=AA\T+\sum_{j,i}t_{ji}v_ju_i\T,
\]
with $\Sigma_{11}$ and $\Sigma_{22}$ as before. This belongs to \eqref{eq:large}: take $W_2=A$, $W_1(t)=A+\sum_{j,i}\frac{t_{ji}}{a_i}v_je_i\T$ and $\Psi_1(t)=\Sigma_{11}-W_1(t)W_1(t)\T$, which is positive definite for small $t$. For $t=u/\sqrt n$ with bounded $u$ the parameters are $\theta+h/\sqrt n$ with bounded $h$.

\emph{Information.} Let $\xi=x_2-AA\T\Sigma_{11}^{-1}x_1$ and $\omega_i=\Var(u_i\T\xi)=\sigma^2(2a_i^2+\sigma^2)/s_i$. The score of $t_{ji}$ at 0 is $(v_j\T x_1)(u_i\T\xi)/(\phi_j\omega_i)$. To see this, note that for a centred normal law with covariance $S$ the score in the direction $\dot S$ is $\frac12(x\T S^{-1}\dot SS^{-1}x-\tr S^{-1}\dot S)$. The quadratic form $(v_j\T x_1)(u_i\T\xi)$ has the matrix $K=\frac12(pg\T+gp\T)$ with $p=(v_j,0)$ and $g=(-\Sigma_{11}^{-1}AA\T u_i,u_i)$. Here $Sp=\phi_j(v_j,0)$ and $Sg=\omega_i(0,u_i)$, so $SKS=\frac{\phi_j\omega_i}2\dot S$ for the derivative $\dot S$ in $t_{ji}$. The variables $v_j\T x_1$ and $u_i\T\xi$ are all independent. So the information matrix is diagonal with the entries $1/(\phi_j\omega_i)$.

\emph{Loss.} The optimal encoder at $t$ has the row space of $\Sigma_{11}^{-1}W_1(t)$. In $\cV=\Sigma_{11}^{1/2}\row(E)$ and the coordinates $Y$ of \eqref{eq:quad} this is the point $Y(t)$ with the components $v_j\T Y_i(t)=\alpha_{ji}t_{ji}$, $\alpha_{ji}=\frac{\sqrt{s_i}}{a_i^2\sqrt{\phi_j}}$. By \eqref{eq:excess} with $W_1(t)$ in place of $A$ the excess of an encoder with the coordinates $Y$ vanishes only for $Y=Y(t)$, and for every $\varepsilon>0$ and small $Y$ and $t$ it is at least $(1-\varepsilon)\sum_i\gamma_i|Y_i-Y_i(t)|^2$. For small $t$ it is bounded from below by a positive constant for all other $\cV$. So for an encoder with the estimate $\hat t_{ji}=v_j\T Y_i/\alpha_{ji}$ of $t$, for every $L>0$ and large $n$,
\[
n\,\mathcal E\ge(1-\varepsilon)\min\Bigl(L,\ \sum_{j,i}\gamma_i\alpha_{ji}^2\bigl|\sqrt n(\hat t_{ji}-t_{ji})\bigr|^2\Bigr),
\]
with $\hat t$ chosen arbitrarily large if $\cV$ has no such coordinates.

The submodel is a regular normal model, so the local asymptotic minimax theorem \cite[Theorem 8.11]{vaart} applies to this loss. As $L\to\infty$ and $\varepsilon\to0$ the bound becomes
\[
\sum_{j,i}\gamma_i\alpha_{ji}^2\,\phi_j\omega_i=(d-r)\sum_i\frac{a_i^2}{s_i}\cdot\frac{s_i}{a_i^4}\cdot\frac{\sigma^2(2a_i^2+\sigma^2)}{s_i}=c .\qedhere
\]
\end{proof}

Masked reconstruction also has $n\,\E\Em\to c$ for each fixed $\nu$, but by Corollary \ref{cor:threshold} (b) not uniformly.

\section{Known structure of the noise}

The bound $c$ holds if nothing is known about the noise. In \eqref{eq:model} the noise is isotropic outside the nuisance, and this can be used. Let the view-1 encoder be spanned by the top $r$ solutions of
\begin{equation}\label{eq:ridge}
\hS_{12}(\hS_{22}+\lambda I)^{-1}\hS_{21}w=\rho\,(\hS_{11}+\lambda I)w,\qquad\lambda\ge0 .
\end{equation}
For $\lambda=0$ this is latent prediction with whitened embeddings. For $\lambda\to\infty$ it becomes partial least squares, the top right singular vectors of $\hS_{21}$.

\begin{theorem}[Ridge]\label{thm:ridge}
For fixed $\nu,\lambda\ge0$ the excess of this encoder satisfies $n\,\E\mathcal E=c(\lambda,\nu)+O(\frac1n)$ with $c(\lambda,\nu)=g(\lambda,\nu)\sum_if_i(\lambda)$, where
\[
g=\frac{q(\nu+\sigma^2)^2}{(\nu+\sigma^2+\lambda)^2}+\frac{(d-r-q)\sigma^4}{(\sigma^2+\lambda)^2},\qquad
f_i=\frac{a_i^2}{s_i^2}\bigl(k_i^2s_i-2k_ia_i^2+s_i\bigr),\quad k_i=\frac{s_i+\lambda}{a_i^2}.
\]
Moreover $c(0,\nu)=c$. If
\begin{equation}\label{eq:cond}
(d-r)\sum_i\frac{f_i(0)}{s_i}<\frac{d-r-q}{\sigma^2}\sum_if_i(0),
\end{equation}
there is a $\lambda>0$ with $\sup_{\nu\ge0}c(\lambda,\nu)<c$. For equal $a_i=a$ the condition is $\frac q{d-r}<\frac{a^2}{a^2+\sigma^2}$.
\end{theorem}
\begin{proof}
\emph{Population.} Let $N=\Sigma_{11}+\lambda I$ and $\mathcal M=\Sigma_{12}(\Sigma_{22}+\lambda I)^{-1}\Sigma_{21}=U\diag(\rho_i(s_i+\lambda))U\T$ with $\rho_i=a_i^4/(s_i+\lambda)^2$. The solutions of \eqref{eq:ridge} for the population are $u_i$ with $\rho_i>0$, and $\rho=0$ on the complement of $\spn U$. So the span of the top $r$ solutions is an analytic function of the joint sample covariance $\hS$ near $\Sigma$. By Lemma \ref{lem:moments} $\E\mathcal E$ is the mean of the quadratic part up to $O(n^{-2})$.

\emph{First order.} Let $\Delta$ denote the deviation of a sample quantity. The space spanned by the solutions is the span of $U+W$ with $PW=0$. Inserting this into \eqref{eq:ridge} and comparing the first-order parts in the complement of $\spn U$, where $(I-P)\mathcal M=0$, gives
\[
W_i=N^{-1}(I-P)\Bigl(\frac{\Delta\mathcal M\,u_i}{\rho_i}-\Delta N\,u_i\Bigr)+O(|\Delta|^2).
\]
This also holds if some $\rho_i$ coincide. Indeed, for the matrix $X$ of the span, $(\mathcal M+\Delta\mathcal M)X=(N+\Delta N)X\Lambda$ with $\Lambda=\diag(\rho_i)+O(|\Delta|)$ for $X=U+W$, and the part in the complement is $(I-P)\Delta\mathcal M\,U=(NW+(I-P)\Delta N\,U)\diag(\rho_i)$ to first order. Since $(I-P)\Sigma_{12}=0$, we have $(I-P)\Delta\mathcal M\,u_i=(I-P)\hS_{12}(\Sigma_{22}+\lambda I)^{-1}\Sigma_{21}u_i=\frac{a_i^2}{s_i+\lambda}(I-P)\hS_{12}u_i$ to first order. Divided by $\rho_i$ the factor is $k_i$. So to first order
\[
W_i=N^{-1}\,\frac1n\sum_{t=1}^n\zeta_t\,(k_iy_{2,t}-y_{1,t}),\qquad\zeta=(I-P)x_1,\quad y_v=u_i\T x_v .
\]
$\zeta$ is independent of $(y_1,y_2)$, and $\E(k_iy_2-y_1)^2=k_i^2s_i-2k_ia_i^2+s_i$. In \eqref{eq:quad} we have $Y_i=s_i^{-1/2}\Sigma_{11}^{1/2}W_i$ to first order. So the mean of the quadratic part is
\[
\sum_i\frac{\gamma_i}{s_i}\,\E\,W_i\T\Sigma_{11}W_i=\frac1n\sum_i\frac{a_i^2}{s_i^2}(k_i^2s_i-2k_ia_i^2+s_i)\,\tr\bigl(((I-P)\Sigma_{11}N^{-1})^2\bigr),
\]
and the trace is $g(\lambda,\nu)$.

\emph{The constants.} For $\lambda=0$ we have $g=d-r$ and $f_i(0)=\frac{a_i^2}{s_i}\bigl(\frac{s_i^2}{a_i^4}-1\bigr)=\frac{\sigma^2(2a_i^2+\sigma^2)}{a_i^2s_i}$, so $c(0,\nu)=c$. For $\lambda>0$ the function $g$ increases in $\nu$ to $g_\infty(\lambda)=q+(d-r-q)\sigma^4/(\sigma^2+\lambda)^2$. At $\lambda=0$ we have $g_\infty=d-r$, $g_\infty'=-2(d-r-q)/\sigma^2$ and $f_i'=\frac{2a_i^2}{s_i^2}\cdot\frac{k_is_i-a_i^2}{a_i^2}=\frac{2f_i(0)}{s_i}$. So \eqref{eq:cond} says that $g_\infty\sum_if_i$ has a negative derivative at $\lambda=0$.
\end{proof}

For $d=12$, $r=2$, $q=3$, $\sigma=\frac12$ and $a=(1,0.7)$ we have $c=12.98$, and $\lambda=0.165$ gives $c(\lambda,\nu)\le10.49$ for all $\nu$ and $c(\lambda,0)=6.87$. For $\lambda\to\infty$ the constant grows like $\nu^2$.

How much can be gained? The next theorem gives a lower bound from the directions outside of signal and nuisance.

\begin{theorem}[Lower bound for known structure]\label{thm:iso}
Let $m=d-\dim\spn(A,B_1,B_2)$. In the model \eqref{eq:model} with the unknown parameters $(A,B_1,B_2,\nu,\sigma^2)$ the local asymptotic minimax risk, defined as in Theorem \ref{thm:lam}, is at least
\[
m\sum_{i=1}^r\frac{\sigma^4(2a_i^2+\sigma^2)}{4a_i^2(a_i^2+\sigma^2)^2} .
\]
\end{theorem}
\begin{proof}
Let $v_1,\dots,v_m$ be an orthonormal basis of the complement of $\spn(A,B_1,B_2)$. Consider the submodel $U(t)=(U+V)(I+V\T V)^{-1/2}$, $V=\sum_{j,i}\frac{t_{ji}}{a_i}v_ju_i\T U$, $A(t)=U(t)\diag(a_i)$, with all other parameters fixed. It satisfies the constraints, and $\partial A/\partial t_{ji}=v_je_i\T$ at $t=0$. In the basis $\frac1{\sqrt2}(u_i,\pm u_i)$, $\frac1{\sqrt2}(v_j,\pm v_j)$ of eigenvectors of the joint covariance $S$, the derivative of $S$ in $t_{ji}$ is $2a_i(\mathbf e\mathbf f\T+\mathbf f\mathbf e\T)$ with $\mathbf e=\frac1{\sqrt2}(u_i,u_i)$ and $\mathbf f=\frac1{\sqrt2}(v_j,v_j)$, whose eigenvalues are $2a_i^2+\sigma^2$ and $\sigma^2$. So the information $\frac12\tr(S^{-1}\dot SS^{-1}\dot S)$ is diagonal with the entries $\frac{4a_i^2}{\sigma^2(2a_i^2+\sigma^2)}$. The optimal encoder has the row space of $\Sigma_{11}(t)^{-1}A(t)$. The columns of $A(t)$ are eigenvectors of $\Sigma_{11}(t)=A(t)A(t)\T+\nu B_1B_1\T+\sigma^2I$, so this is $\spn U(t)$, the span of the $u_i+W_i(t)$ with $W_i(t)=\sum_j\frac{t_{ji}}{a_i}v_j$. For an encoder whose row space is the span of the $u_i+W_i$ with $W_i\perp\spn U$, we have $\Sigma_{11}(t)^{1/2}U(t)=U(t)\diag(\sqrt{s_i})$, so by \eqref{eq:excess} at $t$ the excess is $\sum_i\gamma_i|(I-P_\cV)U(t)e_i|^2$ with $\cV=\Sigma_{11}(t)^{1/2}\row(E)$. It vanishes for $W=W(t)$ only, and its second-order part in $W-W(t)$ depends continuously on $t$. So it is at least $(1-\varepsilon)\sum_i\frac{\gamma_i}{s_i}|\Sigma_{11}^{1/2}(W_i-W_i(t))|^2$ for small $W$ and $t$, by \eqref{eq:quad} at $t=0$. The components along the $v_j$ contribute $\frac{\gamma_i\sigma^2}{s_ia_i^2}|\hat t_{ji}-t_{ji}|^2$ with $\hat t_{ji}=a_iv_j\T W_i$. As in the proof of Theorem \ref{thm:lam} the bound is
\[
m\sum_i\frac{\gamma_i\sigma^2}{s_ia_i^2}\cdot\frac{\sigma^2(2a_i^2+\sigma^2)}{4a_i^2}=m\sum_i\frac{\sigma^4(2a_i^2+\sigma^2)}{4a_i^2s_i^2}.\qedhere
\]
\end{proof}

For one direction and one $i$ this is smaller than the corresponding part of $c$ by the factor $4(1+a_i^2/\sigma^2)$. So there is room for better encoders if the structure is known, in particular for a large signal. One candidate is to fit the model \eqref{eq:model} with free $d\times q$ matrices $B_v$ by the EM algorithm to the sample, and to use the posterior mean of $s$ given $x_1$. In simulations with $n=4000$, $\sigma=\frac12$, $(d,r,q)=(6,1,1)$ with $a=1$ and $(8,2,2)$ with $a=(1,0.7)$, and $\nu=0.5$ and $100$, its mean excess was between about a sixth and a quarter of that of latent prediction with exact whitening. We have no proof for this encoder.

\section{Deep encoders}

\begin{proposition}\label{prop:deep}
Let each view be whitened with its sample mean $\widehat m_v$ and sample covariance, $x\mapsto\hS_{vv}^{-1/2}(x-\widehat m_v)$, and fed to its own network with a linear first layer with the weights $W_v$. Let the weights be initialized independently of the data, such that the law of all weights does not change if $(W_1,W_2)$ is replaced by $(W_1O_1,W_2O_2)$ with orthogonal $O_1,O_2$, for example with independent normal entries of $W_1$ and $W_2$. Let the loss depend on the data only through the embeddings of the two views, and train by gradient descent, on the full sample or on batches chosen independently of the data, for any number of steps. Then for every $n>d$ the law of the excess risk of the trained encoder for view 1 is the same for all $\nu\ge0$. The same holds if the loss is the error of the reconstruction of the whitened view 2 by a decoder whose last layer is linear with weights $V$ without bias, if the law of all weights also does not change if $V$ is replaced by $O_2V$.
\end{proposition}
Here the excess risk is that of the best linear probe for $s$ on the embedding.
\begin{proof}
For one view let $T=T_v$ be as in the proof of Proposition \ref{prop:inv}, and mark the quantities for the data $Tx$ with a prime. Then $\hS'=T\hS T\T$ and $O=\hS'^{-1/2}T\hS^{1/2}$ is orthogonal, as $OO\T=\hS'^{-1/2}T\hS T\T\hS'^{-1/2}=I$. The whitened version of $Tx$ is $O$ times the whitened version of $x$, for every $x$. So the network with first-layer weights $W$ on the transformed data has the same embeddings as the network with the weights $WO$ on the original data. Let $\Phi$ be the orthogonal map of the parameters that replaces $W_v$ by $W_vO_v$ for both views, with the matrix $O=O_v$ of the view, and in the case of reconstruction also the weights $V$ of the last layer of the decoder by $O_2\T V$. Then the losses satisfy $\mathcal L'=\mathcal L\circ\Phi$. So $\nabla\mathcal L'=\Phi\T\,(\nabla\mathcal L)\circ\Phi$, and $\Phi$ maps the iterates of gradient descent for $\mathcal L'$ to those for $\mathcal L$, started from $\Phi\theta_0$. Given the data, $\Phi\theta_0$ has the law of $\theta_0$. So the joint law of the embedding function of a new pair and the signal is the same for the original and the transformed data, and the latter have the law of the model with $\nu=0$.
\end{proof}

The two first layers must be separate: $O_1$ and $O_2$ differ in general, and for a shared first layer the law can depend on $\nu$. The argument also does not apply to the reconstruction of the raw view 2, and it does not apply to optimizers that work coordinate by coordinate, such as Adam. Random directions in the loss, as in LeJEPA \cite{lejepa}, are allowed if they are independent of the data.

\section{Numerical checks}

Table \ref{tab} shows simulations for $d=12$, $r=2$, $q=3$, $\sigma=\frac12$, $a=(1,0.7)$ and $n=4000$, with $c=12.98$ and $\kappa=226.2$. Masked reconstruction follows $c+n\Psi(\nu/n)$, and latent prediction stays at $c$. The quadratic form is accurate only for small $\nu/n$: at $\nu/n=0.01$ the value of $\Psi$ is $1.76$ times $\kappa\tau^2$.

\begin{table}[t]
\centering
\begin{tabular}{rrrrr}
\toprule
$\nu$ & latent prediction & masked reconstruction & $c+n\Psi(\nu/n)$ & $c+\kappa\nu^2/n$\\
\midrule
0 & $13.0\pm0.1$ & $13.0\pm0.1$ & 13.0 & 13.0\\
4 & $13.1\pm0.1$ & $14.1\pm0.1$ & 13.9 & 13.9\\
12 & $12.9\pm0.1$ & $22.8\pm0.3$ & 22.5 & 21.1\\
40 & $13.1\pm0.1$ & $173\pm4$ & 173 & 103\\
400 & $13.1\pm0.1$ & $3751\pm19$ & 3760 & 9061\\
4000 & $12.9\pm0.1$ & $4798\pm13$ & 4816 & $9\cdot10^5$\\
\bottomrule
\end{tabular}
\caption{$n$ times the mean excess risk for $n=4000$, with one standard error, from 2000 runs.}\label{tab}
\end{table}

We also trained small networks with two hidden layers of 64 units with Adam, three runs for each setting, on whitened inputs with $n=4000$. Between $\nu=0$ and $\nu=0.1\,n$ the mean excess of masked reconstruction goes from $0.04$ to $1.31$, out of $\sum_i\gamma_i=1.46$. With the whitened view 2 as the target it goes from $0.04$ to $0.05$, and for latent prediction with the penalty SIGReg of \cite{lejepa} also from $0.04$ to $0.04$. So the picture of the linear model and of Proposition \ref{prop:deep} is the same there, although Adam is not covered by the proposition.

\section{Formal proof}

Parts of the results are proved in Lean 4 \cite{lean} with Mathlib \cite{mathlib}: the matrix steps of Proposition \ref{prop:inv} for $\nu>0$, \eqref{eq:excess} for the explained variance, the algebra in the first part of Proposition \ref{prop:deep}, the constants $c$ and $\kappa$ as means of the quadratic forms (for $c$ from the factorization of the moments of $x_1$ and $\xi$ and of different samples, for $\kappa$ from the fourth-moment formula for normal variables, both as hypotheses), and in Theorem \ref{thm:ridge} the identity $c(0,\nu)=c$, the bound by the limit $\nu\to\infty$ and that \eqref{eq:cond} gives a $\lambda>0$ with $c(\lambda,\nu)<c$ for all $\nu$. The expansions, the lower bounds and the steps from identities to laws are not part of the formal proof. The files and the programs are in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/jepa-masked-reconstruction-threshold}.

\section{Scope}

The dimensions are fixed, and $n$ is large. The constants $C$ and $c_1$ are not explicit. The nuisance is orthogonal to the signal and independent across the views, and all laws are normal. Nuisance that is correlated across the views, as in \cite{align}, is not covered. Alignment can fail there. Latent prediction means exact whitening on the sample with one encoder for each view. We did not analyse a shared encoder, and for the penalties used in practice we have only the invariance of Proposition \ref{prop:deep}. The lower bound of Theorem \ref{thm:iso} counts only some of the directions. If \eqref{eq:cond} fails, as for a weak signal or if $q$ is close to $d-r$, we make no claim on the ridge. The network experiments are small and use one architecture.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}